\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=1in,top=.91in,bottom=1in,footskip=30pt]{geometry}
\usepackage{xcolor}
\definecolor{link}{HTML}{15566A}
\usepackage[colorlinks=true,citecolor=link,linkcolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={A counterexample to the Hofbauer--Sigmund conjecture for replicator dynamics},
 pdfauthor={Oliver Biggar and Christos Papadimitriou},
 pdfkeywords={replicator dynamics, Nash equilibrium, Lyapunov stability, bimatrix games, reversible systems}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newtheorem*{theorem}{Theorem}
\title{A counterexample to the Hofbauer--Sigmund\\conjecture for replicator dynamics}
\author{Oliver Biggar \and Christos Papadimitriou}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}\vspace{8pt}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\vspace{2pt}}
\makeatother
\begin{document}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\maketitle

\begin{abstract}
We give a $3\times3$ bimatrix game with an isolated, fully mixed Nash equilibrium that is Lyapunov stable under replicator dynamics. The game is not rescaled zero-sum, disproving a conjecture of Hofbauer and Sigmund. In fact, both players strictly prefer a second, pure Nash equilibrium. We prove stability using Matveev's theorem on reversible systems.
\end{abstract}

\section{The conjecture and the game}
For mixed strategies $x,y$ the players' payoffs are $u(x,y)=x^\top Ay$ and $v(x,y)=x^\top By$. The two-population replicator equations are
\[
 \dot x_i=x_i\big((Ay)_i-u(x,y)\big),\qquad
 \dot y_j=y_j\big((B^\top x)_j-v(x,y)\big).
\]
An equilibrium is Lyapunov stable if for every $\varepsilon>0$ there is a $\delta>0$ such that every solution starting within $\delta$ of it stays within $\varepsilon$ of it for all future time.

Let $(p,q)$ be a fully mixed Nash equilibrium. If the players switch to $(x,y)$, measure each player's gain from switching against the opponent's \emph{new} strategy by
\[
 G_1(x,y)=(x-p)^\top Ay,\qquad G_2(x,y)=x^\top B(y-q).
\]
At full support every strategy is a best response to the opponent's equilibrium strategy. Thus the Nash--Pareto condition is that at every $(x,y)$ a positive gain for either player implies a strictly negative gain for the other. This is equivalent to the game being rescaled zero-sum ($cG_1+G_2\equiv0$ for some $c>0$) and implies Lyapunov stability \cite[Theorem~10]{HS}.

Hofbauer and Sigmund conjectured the converse for isolated interior equilibria \cite[p.~490]{HS}. We disprove this conjecture, restated as the replicator case of \cite[Conjecture~3.1]{H11}.

\begin{theorem}
Consider the game
\[
 A=\begin{pmatrix}3&1&-4\\-1&0&1\\0&0&0\end{pmatrix},
 \qquad B=-A^\top,\qquad p=\tfrac13(1,1,1)^\top .
\]
The equilibrium $(p,p)$ is isolated and Lyapunov stable under the replicator equations. Both gains are positive at the strict pure equilibrium $(e_1,e_2)$ and at interior profiles arbitrarily close to $(p,p)$.
\end{theorem}

\noindent\textit{Proof.}
Since $Ap=B^\top p=0$, both players are indifferent at $(p,p)$. The last row of $A$ is zero and $\ker A=\R p$. Thus full indifference forces $x=y=p$, proving isolation. Column two of $A$ is $(1,0,0)^\top$ and row one of $B$ is $(-3,1,0)$. Hence $(e_1,e_2)$ is strict and pays $(1,1)$, whereas $(p,p)$ pays $(0,0)$. The gains at $(e_1,e_2)$ are $1-\tfrac13=\tfrac23$ and $1-(-\tfrac23)=\tfrac53$.

For $x_t=(1-t)p+te_1$ and $y_t=(1-t)p+te_2$, bilinearity and indifference give
\[
 \big(G_1(x_t,y_t),G_2(x_t,y_t)\big)
       =t^2\big(\tfrac23,\tfrac53\big),\qquad 0<t<1.
\]
This violates the conjectured condition even locally. It remains to prove stability.

\newpage
\section{Reversibility and a stability criterion}
When $B=-A^\top$, exchanging the players reverses time. Hofbauer \cite[Section~6]{H96} writes this condition as $B=-A$ because his second payoff matrix is our $B^\top$.

Set $U_j=\log(x_j/x_3)$ and $V_j=\log(y_j/y_3)$ for $j=1,2$. For example, $\dot U_j=(Ay)_j-(Ay)_3$. Multiplying the vector field by three, which only changes the time scale, gives
\begin{equation}\label{eq:flow}
 \dot U=LF(V),\qquad \dot V=-LF(U),\qquad
 L=\begin{pmatrix}3&1\\-1&0\end{pmatrix},
 \qquad F_j(s)=\frac{3(e^{s_j}-1)}{1+e^{s_1}+e^{s_2}}.
\end{equation}
The field in \eqref{eq:flow} is real analytic, and $(V(-t),U(-t))$ solves \eqref{eq:flow} whenever $(U(t),V(t))$ does. The log-ratio coordinates send $(p,p)$ to the origin, where $DF(0)=I$. Write $r=\sqrt5$ and set
\[
 S=\begin{pmatrix}2&2\\-3+r&-3-r\end{pmatrix},
 \qquad \omega_1=\frac{3+r}{2},\quad \omega_2=\frac{3-r}{2}.
\]
Since $LS=S\diag(\omega_1,\omega_2)$, the complex variables $z=S^{-1}(U-\ii V)$ have linear part $\dot z_j=\ii\omega_j z_j$. The reverser acts by $z\mapsto-\ii\bar z$. The phase change $z\mapsto e^{\ii\pi/4}z$ turns it into complex conjugation.

\heading{Matveev's criterion}
We use the following case of \cite[Theorem~1 and Remark~1]{M}. Consider a real analytic autonomous system on $\C^2$ reversible under conjugation. Suppose an analytic change of coordinates commuting with conjugation puts it in cubic normal form
\begin{equation}\label{eq:nf}
 \dot z_j=\ii z_j\big(\omega_j+T_{j1}I_1+T_{j2}I_2\big)+O(|z|^4),
 \qquad I_k=|z_k|^2,\quad j=1,2,
\end{equation}
where $T$ is real and $\omega_1,\omega_2>0$. Assume neither frequency is an integer multiple of the other and $\ell\cdot\omega\ne0$ for all $\ell\in\mathbb Z^2$ with $0<\|\ell\|_1\le4$. Define
\begin{equation}\label{eq:sign}
 D_k=\omega_1T_{2k}-\omega_2T_{1k}\qquad(k=1,2).
\end{equation}
If $D_1D_2>0$, the origin is Lyapunov stable for the full system.

Conjugation has two-dimensional $+1$ and $-1$ eigenspaces over $\R$, so $p=q=2$ and $m=0$ in Matveev's notation. The frequency ratio in the cubic truncation satisfies
\[
 \frac{\omega_1+T_{11}I_1+T_{12}I_2}{\omega_2+T_{21}I_1+T_{22}I_2}
 =\frac{\omega_1}{\omega_2}
   -\frac{D_1I_1+D_2I_2}{\omega_2^2}+O(|I|^2).
\]
Thus $I_k=\rho_k^2$ and $a_k=-D_k/\omega_2^2$ in \cite[(2.3)]{M}, so condition~A, $a_1a_2>0$, is exactly our sign test. By \cite[Remark~1]{M}, invariant three-spheres surround the origin at arbitrarily small scales. A trajectory starting inside one cannot cross it.

\heading{Reduction to the cubic terms}
Here $\omega_2/\omega_1=(7-3\sqrt5)/2$ is irrational, so all frequency hypotheses hold. The constant phase change preserves the coefficients of $z_j|z_k|^2$. We therefore compute them in the original complex variables. The expansion $F(s)=s+P_2(s)+P_3(s)+O(|s|^4)$ gives
\begin{equation}\label{eq:taylor}
 P_2(s)=\frac16\begin{pmatrix}s_1^2-2s_1s_2\\s_2^2-2s_1s_2\end{pmatrix},
 \qquad P_3(s)=-\frac1{18}(s_1^2-s_1s_2+s_2^2)s.
\end{equation}

Treat $w=\bar z$ as independent in the polynomial calculation. Put $Z=(z,w)$, $U=S(z+w)/2$, $V=\ii S(z-w)/2$ and $\lambda=\ii(\omega_1,\omega_2,-\omega_1,-\omega_2)$. Writing $\Lambda=\diag(\lambda)$, the field is $\dot Z=\Lambda Z+X_2(Z)+X_3(Z)+O(|Z|^4)$ with
\[
 X_d(Z)=
 \begin{pmatrix}
  S^{-1}L\big(P_d(V)+\ii P_d(U)\big)\\
  S^{-1}L\big(P_d(V)-\ii P_d(U)\big)
 \end{pmatrix},\qquad d=2,3.
\]

\newpage
\section{The cubic calculation}
Let $[Z^\alpha]$ denote coefficient extraction. The substitution $Z_{\rm old}=Z+h_2(Z)$ removes the quadratic part if $Dh_2(Z)\Lambda Z-\Lambda h_2(Z)=X_2(Z)$, or equivalently
\[
 [Z^\alpha]h_{2,j}=\frac{[Z^\alpha]X_{2,j}}{\alpha\cdot\lambda-\lambda_j}
 \qquad (|\alpha|=2).
\]
All these divisors are nonzero. Since $\dot Z$ has no quadratic part, $Dh_2\,\dot Z$ in $\dot Z_{\rm old}=\dot Z+Dh_2\,\dot Z$ contributes no cubic term. Thus the transformed cubic is $X_3+DX_2\,h_2$. At degree three the same division removes all but $z_jz_kw_k$ in component $j=1,2$ and their conjugates.

Both changes commute with $R(z,w)=(-\ii w,\ii z)$. Since $R\Lambda=-\Lambda R$, the operator $h\mapsto Dh\,\Lambda Z-\Lambda h$ anticommutes with $h\mapsto R\circ h\circ R$. At each step reversibility makes the nonresonant right-hand side odd under the latter map, so the unique solution with zero resonant part is even.

For $\alpha=e_j+e_k+e_{k+2}$ we have $T_{jk}=\ii^{-1}[Z^\alpha](X_3+DX_2\,h_2)_j$. Since $\alpha\cdot\lambda=\lambda_j$ and $\partial_\ell X_{2,j}$ is linear, collecting its $Z_a$ term once for each distinct $a$ gives
\[
 [Z^\alpha](DX_2\,h_2)_j
 =\sum_{\ell=1}^4\ \sum_{a:\,\alpha_a>0}
   \frac{(\partial_a\partial_\ell X_{2,j})\,[Z^{\alpha-e_a}]X_{2,\ell}}
        {\lambda_j-\lambda_a-\lambda_\ell}.
\]
For the direct term, put $Q(a,b)=a^2-ab+b^2$. Then \eqref{eq:taylor} gives
\[
 \ii^{-1}[Z^\alpha]X_{3,j}
 =-\frac{(2+\delta_{jk})\omega_j}{72}Q(S_{\cdot k}),\qquad
 Q(S_{\cdot 1})=8(3-r),\quad Q(S_{\cdot 2})=8(3+r).
\]
The direct term and the quadratic correction thus give, respectively,
\[
 T=\frac19\begin{pmatrix}
 -6&-14-6r\\-14+6r&-6
 \end{pmatrix}
 +\frac1{513}\begin{pmatrix}
 110-84r&-854-422r\\-854+422r&110+84r
 \end{pmatrix}.
\]
For example, when $j=k=1$ the contributions from $a=1$ and $a=3$, summed over $\ell$ and divided by $\ii$, are $-4/9$ and $(338-84r)/513$. It follows from \eqref{eq:sign} that
\[
                  (D_1,D_2)=\frac1{513}(330\sqrt5-430,\ 330\sqrt5+430).
\]
Both are positive. Matveev's theorem gives Lyapunov stability at the origin, and the log-ratio chart transfers it to $(p,p)$. \hfill$\square$

\heading{Persistence within the reversible family}
For $(C,-C^\top)$ near $(A,-A^\top)$ the indifference equations and probability constraint remain nonsingular and give a common interior strategy $p(C)$. Centring the log ratios there gives $\dot U=f_C(V)$, $\dot V=-f_C(U)$. The simple positive eigenvalues of $Df_C(0)$ persist, and the excluded frequency ratios are locally finite. Choosing eigenvectors continuously makes $T$ continuous. Thus the sign test, strictness of $(e_1,e_2)$ and positivity of both gains persist.

\end{document}